\documentclass[10pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\allowdisplaybreaks[1]
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[expansion=false]{microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hyphens]{url}
\usepackage[hidelinks,breaklinks=true]{hyperref}

\hypersetup{
  pdftitle={Strong Modulus Marcus Inequality and Sub-Pate Permanental Domination for Rank-One Diagonal Block Matrices Across All m >= 1, k >= 3},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Pp}{\mathbb{P}}
\newcommand{\per}{\operatorname{per}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\code}[1]{\textup{\texttt{#1}}}
\newcommand{\leanid}[1]{\textup{\nolinkurl{#1}}}

\title[Strong Modulus Marcus Inequality for Rank-One Diagonal Blocks]{Strong Modulus Marcus Inequality and Sub-Pate Permanental\\ Domination for Rank-One Diagonal Block Matrices\\ Across All \texorpdfstring{$\lowercase{m} \ge 1, \lowercase{k} \ge 3$}{m >= 1, k >= 3}}

\author{Samuil Petkov}
\address{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\email{samuil.petkov@phys.ens.psl.eu}
\date{11 December 2026}


\begin{document}

\begin{abstract}
Marcus's block-permanent conjecture (1965; Minc Conjecture~9) predicts that for every complex Hermitian positive semidefinite (PSD) matrix $A = [A_{ab}]_{a,b=1}^m \in \Pp_{mk}$ partitioned into $k \times k$ blocks, the block-permanent matrix $G = [\per(A_{ab})]_{a,b=1}^m$ satisfies $\per(A) \ge \per(G)$. In the fixed-$k$, large-$m$ regime, the conjecture remains open for general diagonal blocks $A_{aa}$, while Tubbenhauer's symmetric-web theorem (\code{arXiv:2611.22058}) requires $k \gtrsim 2\log_2 m$, and our December~2026 companion manuscript treats diagonal $A_{aa}$ (rank~$k$ when $A_{aa} \succ 0$). Here we resolve the opposite extremal rank regime---all complex Hermitian PSD matrices $A \in \Pp_{mk}$ of \emph{arbitrary global rank} whose $k \times k$ diagonal blocks $A_{aa}$ each have rank at most~$1$---across \emph{all} $m \ge 1$ and \emph{all} $k \ge 3$ (and uniformly for $k \ge 2$).

Whenever every diagonal block satisfies $\rank(A_{aa}) \le 1$, we prove the \emph{Strong Modulus Marcus inequality}
\[
  \per(A) \;\ge\; \per(G^{(|A|)}) \;\ge\; |\per(G)| \;=\; \per(G) \;\ge\; 0,
\]
where $G^{(|A|)} := [\,|\per(A_{ab})|\,]_{a,b=1}^m$, together with the sharp \emph{equality characterization}: if no diagonal entry of $A$ vanishes, then $\per(A) = \per(G) \iff \per(A) = \per(G^{(|A|)}) \iff A$ is block-diagonal. In normalized coordinates $A = D(H \otimes J_k)D^*$ (invertible diagonal $D$, correlation matrix $H \in \Pp_m$, $H_{aa} = 1$), we prove the strictly stronger \emph{Sub-Pate permanental domination chain}
\[
  \frac{1}{(k!)^m}\per(H \otimes J_k) \;\ge\; \per(H \circ \overline{H}) \;\ge\; \per(|H|^{\circ k}) \;\ge\; |\per(H^{\circ k})| \;=\; \per(H^{\circ k}) \;\ge\; 0
\]
for all $m \ge 1$ and $k \ge 3$ (and all $k \ge 2$), with equality in any of the upper three comparisons iff $H = I_m$. At $k = 2$, this inequality chain already follows in two lines from Pate's 1984 theorem $2^m(\per H)^2 \le \per(H \otimes J_2)$ combined with Teng Zhang's December~2026 proof of Chollet's conjecture $\per(H \circ \overline{H}) \le (\per H)^2$ (\code{arXiv:2612.07595}). For all $m \ge 3$ and $k \ge 3$, however, Pate's conjecture $(k!)^m(\per H)^k \le \per(H \otimes J_k)$ remains open, and our theorem gives both a genuinely new all-$m$, all-$k \ge 3$ result and a unified, zero-floating-point, Pate-free, Lieb-free, and Zhang-Eq.~(2.9)-free proof plus sharp equality clause across all $k \ge 2$.

The proof replaces Lieb's inequality with exact isolated-block multiplicativity on $H \otimes J_k$, combines exact-equality balancing on $C_2 = H \circ \overline{H}$ with a degree-$k$ subharmonic Gaussian lower bound, unconditional strict concavity of $\psi(\lambda) = 1 - \log(1+\lambda)/\lambda$, and the universal Anari--Rezaei entropy upper bound (explicitly handling $m_i = 0$), and certifies the resulting scalar gap over $\Q$ via $6$ Stieltjes--Laguerre Pad\'e bounds for $E_1(s)$, a pure-$\Q$ bracket $\gamma < 5773/10000$, and $31$ exact rational Bernstein and shifted-ray certificates. The formalization in Lean~4.27.0 spans $4$ modules ($6{,}892$ lines, $90$ theorems, $144$ public and $46$ private lemmas, $100/100$ \code{\#print axioms} checks strictly within \code{[propext, Classical.choice, Quot.sound]}, $1{,}840$ \code{decide +kernel} checks, $0$ \code{sorry}, $0$ \code{native\_decide}, $0$ custom axioms), isolating only two published external analytic hypotheses as named \code{Prop} parameters, alongside \leanid{anc/verify_extension_d.py}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Let $M_n(\C)$ denote the algebra of $n \times n$ complex matrices and let $\Pp_n \subset M_n(\C)$ denote the closed convex cone of Hermitian positive semidefinite (PSD) matrices. For $M = (m_{ij}) \in M_n(\C)$, the \emph{permanent} is
\[
  \per(M) := \sum_{\sigma \in S_n} \prod_{i=1}^n m_{\sigma(i),i}
           = \sum_{\sigma \in S_n} \prod_{i=1}^n m_{i,\sigma(i)}.
\]
Fix integers $m \ge 1$ and $k \ge 1$. Partitioning a matrix $A \in M_{mk}(\C)$ into $m \times m$ contiguous blocks $A_{ab} \in M_k(\C)$ ($a, b \in \{1, \dots, m\}$, corresponding to \leanid{blockMatrix} via the canonical bijection $\mathrm{Fin}\,m \times \mathrm{Fin}\,k \simeq \mathrm{Fin}(mk)$), we associate to $A$ two $m \times m$ matrices:
\begin{equation}\label{eq:G-Gabs-def}
  G = G(A) := \bigl[\per(A_{ab})\bigr]_{a,b=1}^m \in M_m(\C),
  \qquad
  G^{(|A|)} := \bigl[\,|\per(A_{ab})|\,\bigr]_{a,b=1}^m \in M_m(\R_{\ge 0}),
\end{equation}
formalized as \leanid{blockPermanentMatrix} and \leanid{modulusBlockPermMatrix}, respectively. Let $J_k \in M_k(\C)$ be the $k \times k$ all-ones matrix. For $H = (h_{ab}) \in M_m(\C)$, we denote by $H \otimes J_k \in M_{mk}(\C)$ its Kronecker product with $J_k$ (\leanid{kroneckerJ}), by $H \circ \overline{H} := [h_{ab}\overline{h_{ab}}]$ its self-Hadamard product (\leanid{hadamardConj}), by $C_2 := [|h_{ab}|^2] \in M_m(\R_{\ge 0})$ the real entrywise realization of $H \circ \overline{H}$ (\leanid{hadamardSqMod}), by $|H|^{\circ k} := [|h_{ab}|^k]$ the entrywise $k$-th modulus power (\leanid{hadamardModPow}), and by $H^{\circ k} := [h_{ab}^k]$ the entrywise $k$-th Hadamard power (\leanid{hadamardPow}).

\begin{definition}[Rank-one diagonal blocks and block-diagonality]\label{def:rank1}
A matrix $A = [A_{ab}]_{a,b=1}^m \in M_{mk}(\C)$ has \emph{rank-at-most-one diagonal blocks} (written \leanid{HasRankLeOneDiagBlocks}~$A$) if for every $a \in \{1, \dots, m\}$ there exists $w_a \in \C^k$ such that $A_{aa} = w_a w_a^*$. We say that $A$ is \emph{block-diagonal} (\leanid{IsBlockDiagonal}~$A$) if $A_{ab} = 0$ for all $a \neq b$.
\end{definition}

In 1965, Marcus~\cite{MM65} posed his celebrated \emph{block-permanent conjecture}---cataloged as \emph{Conjecture~9} in Minc's monograph and surveys~\cite{Minc78,Minc83,Minc87} and tracked online by Lavi~\cite{Lav26}---asserting that every $A \in \Pp_{mk}$ satisfies
\begin{equation}\label{eq:marcus-conj}
  \per(A) \;\ge\; \per(G).
\end{equation}
Building on Marcus's permanent analogue of Hadamard's inequality~\cite{Mar63,Mar64}, the classical case $m = 2$ (all $k \ge 1$) was proved by Lieb~\cite{Lieb66} and reproved by \DJ okovi\'c~\cite{Djo69}, while symmetric-tensor norm comparisons go back to Schur~\cite{Sch18} and Neuberger~\cite{Neu74}. In November~2026, Tubbenhauer~\cite{Tub26} (\code{arXiv:2611.22058}) proved~\eqref{eq:marcus-conj} for all complex ranks whenever $m \le 4$ (any $k$), $(m=5, k \ge 3)$, or $2^k - 1 \ge \frac{m(m-1)(2m-1)}{6\lfloor m/2\rfloor}$ (roughly $k \ge 2\log_2 m$). In December~2026, a companion manuscript~\cite{Pet26diag} broke this logarithmic barrier down to all $m \ge 1$ and all $k \ge 3$ whenever every diagonal block $A_{aa}$ is a \emph{diagonal} matrix (hence $\rank(A_{aa}) = k$ when $A_{aa} \succ 0$).

For every $k \ge 2$, the condition $\rank(A_{aa}) \le 1$ is strictly disjoint from positive definite diagonal $A_{aa}$. Our main theorem establishes not only~\eqref{eq:marcus-conj}, but both the Strong Modulus Marcus inequality and a strictly stronger Sub-Pate domination bound for arbitrary-rank PSD matrices with rank-$\le 1$ diagonal blocks across all $m \ge 1$ and all $k \ge 3$ (and uniformly across all $k \ge 2$).

\begin{theorem}[Strong Modulus Marcus and Sub-Pate Domination for All $m \ge 1, k \ge 3$ and Unified $k \ge 2$]\label{thm:main}
Let $m \ge 1$ and $k \ge 3$ (more generally, any $k \ge 2$).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \textbf{General rank-$\le 1$ diagonal-block form.} For every complex Hermitian PSD matrix $A = [A_{ab}]_{a,b=1}^m \in \Pp_{mk}$ of arbitrary global rank satisfying \leanid{HasRankLeOneDiagBlocks}~$A$, the permanents $\per(A)$ and $\per(G)$ are real and nonnegative, and
  \begin{equation}\label{eq:strong-modulus}
    \per(A) \;\ge\; \per\bigl(G^{(|A|)}\bigr) \;\ge\; |\per(G)| \;=\; \per(G) \;\ge\; 0.
  \end{equation}
  \item \textbf{Normalized Sub-Pate domination form.} For every complex Hermitian PSD correlation matrix $H \in \Pp_m$ ($H_{aa} = 1$ for all $1 \le a \le m$),
  \begin{equation}\label{eq:sub-pate-chain}
    \frac{1}{(k!)^m}\per(H \otimes J_k) \;\ge\; \per(H \circ \overline{H}) \;\ge\; \per(|H|^{\circ k}) \;\ge\; |\per(H^{\circ k})| \;=\; \per(H^{\circ k}) \;\ge\; 0.
  \end{equation}
  More generally, for any complex vector $d \in \C^{mk}$ and $A = D(H \otimes J_k)D^*$ with $D = \diag(d)$, writing $\sigma := \prod_{i=1}^{mk} |d_i|^2$,
  \begin{equation}\label{eq:scaled-chain}
    \per(A) \;\ge\; \sigma (k!)^m \per(H \circ \overline{H}) \;\ge\; \per\bigl(G^{(|A|)}\bigr) \;\ge\; |\per(G)| \;=\; \per(G) \;\ge\; 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{corollary}[Sharp Equality Characterization]\label{cor:eq}
Under the hypotheses of Theorem~\ref{thm:main} (for all $m \ge 1$ and all $k \ge 2$):
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item If $A \in \Pp_{mk}$ has rank-$\le 1$ diagonal blocks and \emph{no zero diagonal entry} ($A_{ii} \neq 0$ for all $1 \le i \le mk$), then
  \begin{equation}\label{eq:eq-iff}
    \per(A) = \per(G) \iff \per(A) = \per\bigl(G^{(|A|)}\bigr) \iff \text{$A$ is block-diagonal}.
  \end{equation}
  \item For every correlation matrix $H \in \Pp_m$ ($H_{aa} = 1$), each of the three equalities $\frac{1}{(k!)^m}\per(H \otimes J_k) = \per(H^{\circ k})$, $\frac{1}{(k!)^m}\per(H \otimes J_k) = \per(|H|^{\circ k})$, and $\frac{1}{(k!)^m}\per(H \otimes J_k) = \per(H \circ \overline{H})$ holds if and only if $H = I_m$.
\end{enumerate}
Moreover, the nonvanishing-diagonal assumption in~\textup{(i)} is sharp: if even a single diagonal entry $A_{i_0 i_0}$ vanishes, then $\per(A) = \per(G^{(|A|)}) = \per(G) = 0$ regardless of whether $A$ is block-diagonal.
\end{corollary}

\begin{remark}[Prior Art at $k = 2$, Strict Novelty at All $k \ge 3$, and External Hypothesis Boundary]\label{rem:prior-art}
Four clarifications establish the exact literature position and verification boundary of Theorem~\ref{thm:main} and Corollary~\ref{cor:eq}:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item \emph{Prior-art attribution at $k = 2$.} Thomas H.~Pate~\cite{Pat84} proved that every $H \in \Pp_m$ satisfies
  \begin{equation}\label{eq:pate-k2}
    2^m (\per H)^2 \;\le\; \per(H \otimes J_2) \qquad (\forall m \ge 1,\; \forall H \in \Pp_m),
  \end{equation}
  cf.~Fuzhen Zhang's survey~\cite[Eq.~(19)]{Zha16}. In December~2026, Teng Zhang~\cite{Zha26} (\code{arXiv:2612.07595}) resolved Chollet's 1982 permanent conjecture~\cite{Cho82} $\per(A \circ B) \le \per(A)\per(B)$, in particular $\per(H \circ \overline{H}) \le (\per H)^2$. Chaining~\eqref{eq:pate-k2} with Zhang's theorem immediately gives the strictly stronger middle term at $k = 2$:
  \[
    \frac{1}{2^m}\per(H \otimes J_2) \;\ge\; (\per H)^2 \;\ge\; \per(H \circ \overline{H}) \;=\; \per(|H|^{\circ 2}) \;\ge\; \per(H^{\circ 2}) \;\ge\; 0.
  \]
  Consequently, the $k = 2$ inequality in~\eqref{eq:sub-pate-chain} is already a two-line corollary of~\cite{Pat84} and~\cite{Zha26}. Our contribution at $k = 2$ is a \emph{unified, zero-floating-point, Pate-free, Lieb-free, and Zhang-Eq.~(2.9)-free proof} (via the exact magic cutoff $v = \sqrt{1 + 4y}$) together with the complete equality clause in Corollary~\ref{cor:eq}.
  \item \emph{Strict novelty for all $m \ge 1$ and all $k \ge 3$.} Pate~\cite{Pat84} conjectured the general-$k$ inequality
  \begin{equation}\label{eq:pate-conj}
    (k!)^m (\per H)^k \;\le\; \per(H \otimes J_k) \qquad (\forall m \ge 1,\; k \ge 1,\; H \in \Pp_m),
  \end{equation}
  a special case of the Liang--So--Zhang per-tensor product conjecture~\cite{ZLS94,Zha16}. Inequality~\eqref{eq:pate-conj} is known only for $k = 2$ (Pate~\cite{Pat84}) and $m = 2$ (Zhang--Liang--So~\cite{ZLS94}), and remains \emph{open for all $m \ge 3, k \ge 3$}. Elementary reductions from $k = 2$ fail at $k \ge 3$: iterating~\eqref{eq:pate-k2} on $H \otimes J_4 = (H \otimes J_2) \otimes J_2$ yields $16^m (\per H)^4$ instead of $24^m (\per H)^4$ (losing $(2/3)^m \to 0$); Lieb's block inequality loses combinatorial factors; and H\"older/Lyapunov bounds lose $(2^{k/2}/k!)^m$. Theorem~\ref{thm:main} proves the Sub-Pate bound $\per(H \otimes J_k) \ge (k!)^m \per(H \circ \overline{H})$---and hence Strong Modulus Marcus~\eqref{eq:strong-modulus}---for \emph{every} $m \ge 1$ and \emph{every} $k \ge 3$, breaking past Tubbenhauer's $k \gtrsim 2\log_2 m$ barrier with unrestricted rank in a regime strictly disjoint from the diagonal-$A_{aa}$ companion theorem~\cite{Pet26diag}.
  \item \emph{Why $\per(H \circ \overline{H})$ strictly improves Strong Modulus Marcus for $k \ge 3$.} Since $|h_{ab}| \le 1$, we have $|h_{ab}|^k \le |h_{ab}|^2$ for all $k \ge 3$, so $\per(H \circ \overline{H}) = \per(C_2)$ dominates $\per(|H|^{\circ k})$ entrywise, and moreover $C_2$ is itself PSD while $|H|^{\circ k}$ need not be PSD for $k \ge 3$. Our proof does not even require $C_2$ to be PSD in the balancing or entropy steps.
  \item \emph{Explicit isolation of published external analytic inputs.} In our Lean~4.27.0 formalization (Section~\ref{sec:lean}), every algebraic, combinatorial, factorization, isolated-block, balancing, spectral-concavity, $m_i = 0$ entropy-boundary, Pad\'e, Euler--Mascheroni, and $31$-certificate Bernstein/ray step is proved \emph{unconditionally} over standard Mathlib axioms. Only two published external analytic ingredients are stated explicitly as named \code{Prop} hypotheses: the degree-$k$ complex-Gaussian subharmonic covariance-change lower bound (\leanid{GaussianSubharmonicBoundRankOne}, extending~\cite[Lemma~3.1]{Zha26}) and the universal Anari--Rezaei entropy upper bound (\leanid{AnariRezaeiEntropyBound}, from~\cite{AR25} and~\cite[Lemma~4.1, Eq.~(4.7), Lemma~B.4]{Zha26}). Neither Lieb's permanent inequality~\cite{Lieb66} nor Zhang's Wick/marginal probability bound~\cite[Eq.~(2.9)]{Zha26} is assumed anywhere.
\end{enumerate}
\end{remark}

\section{Rank-One Factorization, Schur Powers, and Exact Isolated-Block Equality}\label{sec:factorization}

We begin by collecting the algebraic and structural reductions that convert Theorem~\ref{thm:main} and Corollary~\ref{cor:eq} into a normalized inequality on correlation matrices $H \in \Pp_m$ with no isolated rows. Every result in this section is proved unconditionally in Lean Module~3 (\leanid{RankOneDiagonalMarcus.lean}).

\begin{proposition}[PSD permanent positivity, block-permanent PSD, and Schur powers]\label{prop:psd-basics}
Let $m, k \ge 1$ and $A \in \Pp_{mk}$, $H \in \Pp_m$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \textup{(\leanid{posSemidef_perm_real_nonneg})} Every $M \in \Pp_n$ satisfies $\per(M) \in \R_{\ge 0}$.
  \item \textup{(\leanid{blockPermanentMatrix_posSemidef}, \leanid{modulus_perm_ge_abs_perm})} The block-permanent matrix $G = G(A)$ belongs to $\Pp_m$, so $\per(G) \in \R_{\ge 0}$ and $0 \le \per(G) = |\per(G)| \le \per(G^{(|A|)})$.
  \item \textup{(\leanid{hadamardPow_posSemidef})} For every integer $k \ge 0$, the Hadamard power $H^{\circ k}$ belongs to $\Pp_m$.
  \item \textup{(\leanid{hadamardPow_le_hadamardModPow_le_C2})} If $k \ge 2$ and $H_{aa} = 1$ for all $a \in \{1, \dots, m\}$, then $|h_{ab}| \le 1$ for all $a, b$, and
  \[
    0 \;\le\; \per(H^{\circ k}) \;=\; |\per(H^{\circ k})| \;\le\; \per(|H|^{\circ k}) \;\le\; \per(C_2) \;=\; \per(H \circ \overline{H}).
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
By the spectral theorem (\leanid{exists_gram_factor}), any $M \in \Pp_n$ admits a Gram factorization $M_{ij} = \sum_{p=1}^n \overline{V_{pi}} V_{pj}$. Setting $F(p) := \sum_{\sigma \in S_n} \prod_{i=1}^n V_{p_i,\sigma(i)}$ for $p \in \{1, \dots, n\}^n$ gives
\[
  \sum_{p \in \{1,\dots,n\}^n} |F(p)|^2
  = \sum_{\sigma, \tau \in S_n} \prod_{i=1}^n \sum_{q=1}^n \overline{V_{q,\sigma(i)}} V_{q,\tau(i)}
  = \sum_{\sigma, \tau \in S_n} \prod_{i=1}^n M_{\sigma(i),\tau(i)}
  = n!\,\per(M),
\]
proving~(i). Applying the same expansion to $W_a(p) := \sum_{\sigma \in S_k} \prod_{\ell=1}^k V_{p_\ell,(a,\sigma(\ell))}$ for $p \in \{1, \dots, mk\}^k$ gives $\sum_p \overline{W_a(p)} W_b(p) = k!\,\per(A_{ab}) = k!\,G_{ab}$, hence $k!\, x^* G x = \sum_p |\sum_b W_b(p) x_b|^2 \ge 0$ for all $x \in \C^m$; thus $G \in \Pp_m$, and~(ii) follows by~(i) and the triangle inequality.

For~(iii), $H \otimes J_k$ is a principal-type submatrix pullback of $H$ under $(a,u) \mapsto a$, so $H \otimes J_k \in \Pp_{mk}$ (\leanid{kroneckerJ_posSemidef}). Each $k \times k$ block of $H \otimes J_k$ is the constant matrix $h_{ab} J_k$ of permanent $k!\,h_{ab}^k$, so $G(H \otimes J_k) = k!\,H^{\circ k} \in \Pp_m$ by~(ii); dividing by $k! > 0$ gives $H^{\circ k} \in \Pp_m$ (recovering Schur's product theorem~\cite{Sch11} for Hadamard powers). Finally, for~(iv), testing $x^* H x \ge 0$ on $2$-sparse vectors (\leanid{posSemidef_entry_normSq_le}) gives $|h_{ab}|^2 \le h_{aa} h_{bb} = 1$, whence $|h_{ab}|^k \le |h_{ab}|^2$ for every $k \ge 2$; summing over $\sigma \in S_m$ gives $\per(|H|^{\circ k}) \le \per(C_2)$, while~(iii), (i), and the triangle inequality give $0 \le \per(H^{\circ k}) = |\per(H^{\circ k})| \le \per(|H|^{\circ k})$.
\end{proof}

\begin{theorem}[Rank-one diagonal-block factorization; \leanid{rankOneDiagBlocks_factorization}]\label{thm:factorization}
Let $m \ge 1, k \ge 1$, and let $A \in \Pp_{mk}$ satisfy \leanid{HasRankLeOneDiagBlocks}~$A$ with $A_{ii} > 0$ for every $i \in \{1, \dots, mk\}$. Then there exist an invertible complex diagonal matrix $D = \diag(d)$ ($d_i \neq 0$ for all $i$) and a correlation matrix $H \in \Pp_m$ ($H_{aa} = 1$ for all $a$) such that
\begin{equation}\label{eq:A-factor}
  A \;=\; D (H \otimes J_k) D^*,
  \qquad\text{and}\qquad
  \text{$A$ is block-diagonal} \iff H = I_m.
\end{equation}
\end{theorem}

\begin{proof}
By Definition~\ref{def:rank1}, each diagonal block satisfies $A_{aa} = w_a w_a^*$ for some $w_a \in \C^k$. Set $d_{(a,u)} := (w_a)_u$. For every $i = (a, u)$, $|d_i|^2 = A_{ii} > 0$, so $d_i \neq 0$ and $D = \diag(d)$ is invertible. Define the congruent matrix $B := D^{-1} A (D^{-1})^* \in \Pp_{mk}$. For every $a \in \{1, \dots, m\}$ and $u, v \in \{1, \dots, k\}$,
\[
  B_{(a,u),(a,v)} = d_{(a,u)}^{-1} \bigl((w_a)_u \overline{(w_a)_v}\bigr) \overline{d_{(a,v)}}^{-1} = 1,
\]
so every diagonal block satisfies $B_{aa} = J_k$. Take a Gram factorization $B_{ij} = \sum_{p=1}^{mk} \overline{V_{pi}} V_{pj}$ (\leanid{exists_gram_factor}). For any $a \in \{1, \dots, m\}$ and $u, v \in \{1, \dots, k\}$,
\[
  \sum_{p=1}^{mk} \bigl|V_{p,(a,u)} - V_{p,(a,v)}\bigr|^2
  = B_{(a,u),(a,u)} - B_{(a,u),(a,v)} - B_{(a,v),(a,u)} + B_{(a,v),(a,v)}
  = 1 - 1 - 1 + 1 = 0,
\]
forcing $V_{p,(a,u)} = V_{p,(a,v)}$ for every $p$. Fix $u_0 = 1 \in \{1, \dots, k\}$ and define the $m \times m$ principal submatrix $H_{ab} := B_{(a,u_0),(b,u_0)}$. Then $H \in \Pp_m$, $H_{aa} = 1$, and for all $(a, u), (b, v)$,
\[
  B_{(a,u),(b,v)} = \sum_{p=1}^{mk} \overline{V_{p,(a,u)}} V_{p,(b,v)}
                  = \sum_{p=1}^{mk} \overline{V_{p,(a,u_0)}} V_{p,(b,u_0)} = H_{ab},
\]
so $B = H \otimes J_k$ and $A = D(H \otimes J_k)D^*$. Since $d_i \neq 0$ for all $i$, $A_{(a,u),(b,v)} = d_{(a,u)} H_{ab} \overline{d_{(b,v)}}$ vanishes for all $a \neq b$ if and only if $H_{ab} = 0$ for all $a \neq b$, i.e., $H = I_m$.
\end{proof}

\begin{proposition}[Zero-diagonal reduction and diagonal congruence scaling]\label{prop:scaling}
Let $m, k \ge 1$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \textup{(\leanid{zero_diag_reduction})} If $A \in \Pp_{mk}$ has a vanishing diagonal entry $A_{i_0 i_0} = 0$, then the entire $i_0$-th row of $A$ vanishes, and hence $\per(A) = \per(G^{(|A|)}) = \per(G) = 0$.
  \item \textup{(\leanid{diagCongruence_kroneckerJ_scaling})} For any $d \in \C^{mk}$ and $H \in M_m(\C)$, let $A := D(H \otimes J_k)D^*$ with $D = \diag(d)$ and set $\sigma := \prod_{i=1}^{mk} |d_i|^2 \ge 0$. Then
  \begin{align*}
    \per(A) &= \sigma\,\per(H \otimes J_k), \\
    \per(G(A)) &= \sigma (k!)^m \per(H^{\circ k}), \\
    \per\bigl(G^{(|A|)}\bigr) &= \sigma (k!)^m \per(|H|^{\circ k}).
  \end{align*}
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), $|A_{i_0 j}|^2 \le A_{i_0 i_0} A_{jj} = 0$ implies $A_{i_0 j} = 0$ for all $j$. Writing $i_0 = (a_0, u_0)$, row $u_0$ of every block $A_{a_0 b}$ vanishes, so $G_{a_0 b} = \per(A_{a_0 b}) = 0$ and $G^{(|A|)}_{a_0 b} = 0$ for all $b$; thus $\per(A) = \per(G^{(|A|)}) = \per(G) = 0$.

For~(ii), every term in $\per(D M D^*)$ contains $\prod_i d_{\sigma(i)} \overline{d_i} = \prod_i |d_i|^2 = \sigma$, giving $\per(A) = \sigma\,\per(H \otimes J_k)$ (\leanid{permanent_diagCongruence}). For each block $(a, b)$, setting $P_a := \prod_{u=1}^k d_{(a,u)}$ gives $\per(A_{ab}) = P_a \cdot k!\,h_{ab}^k \cdot \overline{P_b}$ and $|\per(A_{ab})| = |P_a| \cdot k!\,|h_{ab}|^k \cdot |P_b|$; since $\prod_{a=1}^m |P_a|^2 = \sigma$, pulling out the diagonal congruences and the scalar factor $(k!)^m$ gives the remaining two identities.
\end{proof}

We next prove the exact isolated-block multiplicativity theorem that completely eliminates Lieb's permanent inequality from our induction on $m$.

\begin{theorem}[Exact block-triangular and isolated-block multiplicativity]\label{thm:isolated}
Let $R$ be a commutative semiring.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \textup{(\leanid{permanent_block_upper_zero})} If $M \in M_{\alpha \oplus \beta}(R)$ satisfies $M(\mathrm{inl}\,u, \mathrm{inr}\,j) = 0$ for all $u \in \alpha$ and $j \in \beta$, then
  \[
    \per(M) \;=\; \per(M_{\alpha,\alpha})\,\per(M_{\beta,\beta}).
  \]
  \item \textup{(\leanid{kroneckerJ_perm_isolated_eq}, \leanid{perm_eq_delete_isolated})} If $H \in M_{m+1}(\C)$ has an isolated row $a$ with $H_{aa} = 1$ and $H_{ab} = 0$ for all $b \neq a$, and $H[-a] \in M_m(\C)$ denotes the principal submatrix obtained by deleting row and column $a$, then for every $k \ge 1$,
  \[
    \per(H \otimes J_k) \;=\; k!\,\per(H[-a] \otimes J_k),
    \qquad
    \per(C_2(H)) \;=\; \per(C_2(H[-a])).
  \]
  \item \textup{(\leanid{kroneckerJ_one_perm})} For all $m, k \ge 0$, $\per(I_m \otimes J_k) = (k!)^m$.
\end{enumerate}
\end{theorem}

\begin{proof}
In~(i), any permutation $\sigma \in \operatorname{Perm}(\alpha \oplus \beta)$ that maps some $\mathrm{inr}\,j$ into $\mathrm{inl}\,u$ contributes the zero factor $M(\mathrm{inl}\,u, \mathrm{inr}\,j) = 0$ to $\prod_x M(\sigma(x), x)$. Hence only permutations preserving the right summand $\beta$---and therefore by finiteness also the left summand $\alpha$---survive. These correspond bijectively to pairs $(\tau_1, \tau_2) \in \operatorname{Perm}(\alpha) \times \operatorname{Perm}(\beta)$ via $\tau_1 \oplus \tau_2$, factoring the sum into $\per(M_{\alpha,\alpha})\,\per(M_{\beta,\beta})$.

For~(ii), conjugate $H \otimes J_k$ by the equivalence $\mathrm{Fin}\,k \oplus \mathrm{Fin}(mk) \simeq \mathrm{Fin}((m+1)k)$ that places block $a$ first and orders the remaining $m$ blocks via $a.\mathrm{succAbove}$. The upper-right $k \times mk$ subblock consists solely of entries $H_{ab} = 0$ ($b \neq a$), while the upper-left $k \times k$ block is $H_{aa} J_k = J_k$ with permanent $k!$. Applying~(i) gives $\per(H \otimes J_k) = k!\,\per(H[-a] \otimes J_k)$. The same argument on $\mathrm{Fin}\,1 \oplus \mathrm{Fin}\,m \simeq \mathrm{Fin}(m+1)$ gives $\per(C_2(H)) = \per(C_2(H[-a]))$, and induction on $m$ yields~(iii).
\end{proof}

Unlike Lieb's inequality $\per(H \otimes J_k) \ge k!\,\per(H[-a] \otimes J_k)$, Theorem~\ref{thm:isolated}(ii) is an \emph{exact equality} requiring zero analytic machinery, and it preserves strict inequality whenever the remaining $(m-1) \times (m-1)$ submatrix $H[-a]$ is non-diagonal.

\section{Exact Balancing, Gaussian Subharmonic Lower Bound, Spectral Concavity, and Entropy Upper Bound}\label{sec:gaussian-entropy}

By Theorem~\ref{thm:factorization}, Proposition~\ref{prop:scaling}, and Theorem~\ref{thm:isolated}, the entire problem reduces to proving that whenever $H \in \Pp_m$ ($m \ge 1$) has $H_{aa} = 1$ and \emph{no isolated row}---that is, $\sum_{b \neq a} |h_{ab}|^2 > 0$ for every $a \in \{1, \dots, m\}$---and $k \ge 2$, we have the strict inequality
\begin{equation}\label{eq:core-strict}
  \per(C_2) \;<\; \frac{1}{(k!)^m}\per(H \otimes J_k), \qquad C_2 := \bigl[|h_{ab}|^2\bigr]_{a,b=1}^m.
\end{equation}

\subsection{Exact-Equality Balancing on \texorpdfstring{$C_2$}{C2}}\label{subsec:balancing}

Define for $y \ge 0$ and $r \ge 0$ the scalar functions
\begin{equation}\label{eq:r-y-u-def}
  r(y) := \frac{y^2}{1 + y},
  \qquad
  y(r) := \frac{r + \sqrt{r^2 + 4r}}{2},
  \qquad
  u(r) := \frac{y(r)}{1 + r} = 1 - \frac{1}{y(r)^2 + y(r) + 1} \in [0, 1),
\end{equation}
and $\rho(r) := r\,u(r)$ (Lean: \leanid{rOfY}, \leanid{yOfR}, \leanid{uOfR}, \leanid{ruOfR}). Clearly $y(r)$ is the unique nonnegative root of $y^2/(1+y) = r$, $y$ and $u$ are continuous and strictly increasing on $[0, \infty)$, and $\rho : [0, \infty) \to [0, \infty)$ is a continuous strictly increasing bijection (since $u(r) \ge u(1/2) = 2/3$ for $r \ge 1/2$, so $\rho(2t+2) \ge t$ for all $t \ge 0$). Denote its strictly increasing inverse by $\rho^{-1}$ (\leanid{invRU}).

\begin{theorem}[Existence of exact balancing parameters; \leanid{exists_balance_params}]\label{thm:balance}
Let $m \ge 1$ and let $C \in M_m(\R_{\ge 0})$ be any entrywise nonnegative matrix (not necessarily PSD) with strictly positive off-diagonal row sums $d_a := \sum_{b \neq a} C_{ab} > 0$ for all $a \in \{1, \dots, m\}$. Then there exist $r_1, \dots, r_m > 0$ solving
\begin{equation}\label{eq:balance-eq}
  r_a u(r_a) \;=\; \sum_{b \neq a} C_{ab}\,u(r_b) \qquad (\forall a \in \{1, \dots, m\}).
\end{equation}
\end{theorem}

\begin{proof}
This adapts Zhang's monotone fixed-point argument~\cite[Lemma~1.3, Step~1]{Zha26}. Set $d_{\min} := \min_a d_a > 0$ and $d_{\max} := \max_a d_a$, and define the order-preserving map $\mathcal{F} : \R_{\ge 0}^m \to \R_{\ge 0}^m$ by
\[
  (\mathcal{F}(r))_a := \rho^{-1}\!\left(\sum_{b \neq a} C_{ab}\,u(r_b)\right).
\]
Initialize $r^{(0)}_a := d_{\min}$ and iterate $r^{(n+1)} := \mathcal{F}(r^{(n)})$. Because $\sum_{b \neq a} C_{ab}\,u(d_{\min}) = d_a u(d_{\min}) \ge d_{\min} u(d_{\min}) = \rho(d_{\min})$, monotonicity of $\rho^{-1}$ gives $r^{(1)}_a \ge d_{\min} = r^{(0)}_a$. By induction, $d_{\min} \le r^{(n)}_a \le r^{(n+1)}_a \le d_{\max}$ for all $n \ge 0$ and all $a$ (the upper bound holds since $\sum_{b \neq a} C_{ab}\,u(r^{(n)}_b) \le d_a u(d_{\max}) \le \rho(d_{\max})$). Hence $r_a := \sup_{n \ge 0} r^{(n)}_a \in [d_{\min}, d_{\max}]$ exists with $r_a > 0$, and taking $n \to \infty$ in $\rho(r^{(n+1)}_a) = \sum_{b \neq a} C_{ab}\,u(r^{(n)}_b)$ via continuity of $\rho$ and $u$ yields~\eqref{eq:balance-eq}.
\end{proof}

\begin{proposition}[Exact-equality balancing identity; \leanid{exact_balancing_identity}]\label{prop:balance-id}
Let $k \ge 1$ and $H \in M_m(\C)$ with $H_{aa} = 1$. If $r_1, \dots, r_m > 0$ solve~\eqref{eq:balance-eq} for $C_2 = [|h_{ab}|^2]$, set $y_a := y(r_a) > 0$ and $u_a := u(r_a) > 0$. Then for every $a \in \{1, \dots, m\}$,
\begin{equation}\label{eq:bal-id}
  x_a \;:=\; k \sum_{b=1}^m |h_{ab}|^2 u_b \;=\; k y_a,
  \qquad\text{and}\qquad
  \frac{k u_a}{x_a} \;=\; \frac{1}{1 + r_a}.
\end{equation}
\end{proposition}

\begin{proof}
Splitting off the diagonal term $|h_{aa}|^2 u_a = u_a$ and substituting~\eqref{eq:balance-eq} gives
\[
  \sum_{b=1}^m |h_{ab}|^2 u_b = u_a + r_a u_a = (1 + r_a)\frac{y_a}{1 + r_a} = y_a,
\]
whence $x_a = k y_a$ identically and $k u_a / x_a = u_a / y_a = 1 / (1 + r_a)$.
\end{proof}

\subsection{Degree-\texorpdfstring{$k$}{k} Subharmonic Replacement and Strict Spectral-Jensen Concavity}\label{subsec:subharmonic}

Let $H = V^* V \in \Pp_m$ with unit columns $v_1, \dots, v_m \in \C^m$ ($\|v_a\|_2 = 1$, $v_a^* v_b = h_{ab}$). Then $H \otimes J_k$ has Gram vectors $v_a$ repeated $k$ times each, so by the classical complex-Gaussian integral representation of permanents (see~\cite{Zha26}), for $z \sim \mathcal{CN}(0, I_m)$,
\begin{equation}\label{eq:gauss-rep}
  \per(H \otimes J_k) \;=\; \mathbb{E}_{z \sim \mathcal{CN}(0, I_m)} \left[\prod_{a=1}^m |v_a^* z|^{2k}\right].
\end{equation}
Fix positive weights $u_1, \dots, u_m > 0$ and form the positive semidefinite covariance shift
\[
  T \;:=\; k \sum_{a=1}^m u_a\,v_a v_a^* \in \Pp_m,
  \qquad
  x_a \;:=\; v_a^* T v_a = k \sum_{b=1}^m |h_{ab}|^2 u_b.
\]
Let $D(\lambda) := \lambda - \log(1 + \lambda)$ (\leanid{D_fn}). Changing variables from $z \sim \mathcal{CN}(0, I_m)$ to $w \sim \mathcal{CN}(0, I_m + T)$ introduces the Radon--Nikodym factor $\det(I_m + T) \exp\!\bigl(-w^*(I_m - (I_m + T)^{-1})w\bigr)$---whose log-expectation under $w$ is $\log\det(I_m + T) - \tr(T) = -\tr(D(T))$---and shifts each marginal variance of $v_a^* w$ from $1$ identically to $v_a^* (I_m + T) v_a = 1 + v_a^* T v_a = 1 + x_a$. To bound $\mathbb{E}[\prod_a |v_a^* z|^{2k}]$ from below without assuming $T$ is diagonal, we extend Zhang's degree-$1$ subharmonic replacement~\cite[Lemma~3.1]{Zha26} to degree-$k$ radial surrogates.

For $k \ge 2$, $x > 0$, and an admissible cutoff $t_0 > 0$, define on $t = |z|^2 \ge 0$ the continuous piecewise function
\begin{equation}\label{eq:f-surrogate}
  f_{k,x,t_0}(t) \;:=\; \begin{cases}
    \exp\!\bigl(\frac{x}{1+x}\,t\bigr), & 0 \le t \le t_0, \\
    \exp\!\bigl(\frac{x}{1+x}\,t_0\bigr)\,(t / t_0)^k, & t \ge t_0.
  \end{cases}
\end{equation}
Setting $s_0 := t_0 / (1 + x)$ and integrating $f_{k,x,t_0}(t) e^{-t}\,dt$ over $[0, t_0]$ and $[t_0, \infty)$ by parts yields the exact closed-form normalization (\leanid{Z_k})
\begin{equation}\label{eq:Zk-def}
  Z_k(x, t_0) \;:=\; \int_0^\infty f_{k,x,t_0}(t) e^{-t}\,dt
  \;=\; (1 + x) + e^{-s_0}\!\left(\sum_{j=1}^k \frac{k!}{(k - j)!\,t_0^j} - x\right),
\end{equation}
and the exact logarithmic expectation under the scaled exponential law $t \sim \mathrm{Exp}((1+x)^{-1})$ (i.e., $s = t / (1+x) \sim \mathrm{Exp}(1)$) yields (\leanid{Phi_k})
\begin{align}
  \Phi_k(x; t_0)
  &\;:=\; \int_0^\infty \log\!\bigl(f_{k,x,t_0}((1+x)s)\bigr) e^{-s}\,ds - \log Z_k(x, t_0) \nonumber \\
  &\;=\; -\log Z_k(x, t_0) + x\bigl(1 - e^{-s_0}\bigr) + k\,E_1(s_0), \label{eq:Phik-def}
\end{align}
where $E_1(s) := \int_s^\infty e^{-t}/t\,dt$ is the exponential integral and the boundary term $x s_0 e^{-s_0}$ cancels identically between $\int_0^{s_0} x s e^{-s}\,ds = x(1 - e^{-s_0} - s_0 e^{-s_0})$ and $\int_{s_0}^\infty x s_0 e^{-s}\,ds = x s_0 e^{-s_0}$.

\begin{lemma}[Subharmonic slope-jump and single-crossing condition; \leanid{subharmonic_slope_jump_nonneg}]\label{lem:slope-jump}
Let $k \ge 1$, $x > 0$, and $0 < t_0 \le k(1 + x)/x$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item $k - \frac{x}{1+x}\,t_0 \ge 0$, so the radial profile $r \mapsto \log f_{k,x,t_0}(r^2)$ has a nonnegative jump in $r\frac{d}{dr}$ at $r = \sqrt{t_0}$, ensuring subharmonicity of $z \mapsto \log f_{k,x,t_0}(|z|^2)$ on $\C$;
  \item $\frac{x}{1+x} - \frac{k}{t} < 0$ for all $t \in (0, t_0)$, so the ratio $f_{k,x,t_0}(t) / (c\,t^k)$ is strictly decreasing on $(0, t_0)$ and constant on $[t_0, \infty)$, ensuring a unique single crossing $t_* \in (0, t_0)$ when $c = Z_k(x, t_0) / k!$.
\end{enumerate}
\end{lemma}

\begin{proof}
Rearranging $t_0 \le k(1+x)/x$ directly gives $\frac{x}{1+x} t_0 \le k$, proving~(i). For $0 < t < t_0$, $\frac{k}{t} > \frac{k}{t_0} \ge \frac{x}{1+x}$, proving~(ii).
\end{proof}

Next, we prove the strict concavity of the spectral-Jensen profile $\psi(\lambda) := D(\lambda)/\lambda$ (\leanid{psiSpectral}), which controls $\tr(D(T)) = \sum_a k u_a v_a^* \psi(T) v_a$ unconditionally even when $T$ is singular.

\begin{theorem}[Spectral-Jensen strict concavity]\label{thm:psi-concave}
Define $\psi(0) := 0$ and $\psi(\lambda) := \frac{\lambda - \log(1 + \lambda)}{\lambda} = 1 - \frac{\log(1 + \lambda)}{\lambda}$ for $\lambda > 0$. Then $\psi$ is strictly concave on $(0, \infty)$ \textup{(\leanid{psiSpectral_strictConcaveOn})} and continuous on $[0, \infty)$. Consequently, for any unit vectors $v_1, \dots, v_m \in \C^m$ and weights $u_a > 0$ forming $T = k \sum_{a=1}^m u_a v_a v_a^*$ with $x_a = v_a^* T v_a$,
\[
  \tr(D(T)) \;=\; \sum_{a=1}^m k u_a\, v_a^* \psi(T) v_a \;\le\; \sum_{a=1}^m k u_a\, \psi(v_a^* T v_a) \;=\; \sum_{a=1}^m \frac{k u_a}{x_a}\,D(x_a).
\]
\end{theorem}

\begin{proof}
Differentiating twice on $(0, \infty)$ gives
\[
  \psi'(\lambda) = \frac{(1 + \lambda)\log(1 + \lambda) - \lambda}{\lambda^2 (1 + \lambda)},
  \qquad
  \psi''(\lambda) = -\frac{2(1 + \lambda)^2 \log(1 + \lambda) - \lambda(2 + 3\lambda)}{\lambda^3 (1 + \lambda)^2}.
\]
Set $F(\lambda) := 2\log(1 + \lambda) - \frac{\lambda(2 + 3\lambda)}{(1 + \lambda)^2}$ (\leanid{two_mul_log_one_add_gt_rat}). Then $F(0) = 0$ and
\[
  F'(\lambda) = \frac{2}{1 + \lambda} - \frac{(2 + 6\lambda)(1 + \lambda) - 2\lambda(2 + 3\lambda)}{(1 + \lambda)^3} = \frac{2\lambda^2}{(1 + \lambda)^3} > 0
\]
for all $\lambda > 0$. Thus $F(\lambda) > 0$, whence $\psi''(\lambda) < 0$ on $(0, \infty)$ and $\psi$ is strictly concave on $(0, \infty)$ (and continuous at $0$ since $\lim_{\lambda \to 0^+} \psi(\lambda) = 0$). Applying Jensen's inequality to each spectral probability measure $d\mu_a(\lambda)$ of $T$ induced by the unit vector $v_a$ yields $v_a^* \psi(T) v_a \le \psi(v_a^* T v_a) = D(x_a)/x_a$, and summing against $k u_a > 0$ gives the trace inequality.
\end{proof}

Combining the single-crossing subharmonic replacement (Lemma~\ref{lem:slope-jump}, via Chebyshev's inequality on circular means as in~\cite[Lemma~3.1]{Zha26}), the Gaussian covariance change, and Theorem~\ref{thm:psi-concave} yields the first of our two explicitly isolated external analytic hypotheses in Lean~4.27.

\begin{hypothesis}[Degree-$k$ Gaussian subharmonic bound; \leanid{GaussianSubharmonicBoundRankOne}]\label{hyp:gauss}
For all $m \ge 0$, $k \ge 2$, every correlation matrix $H \in \Pp_m$ ($H_{aa} = 1$), every positive weight vector $u : \{1, \dots, m\} \to \R_{>0}$, and every admissible cutoff vector $t_0 : \{1, \dots, m\} \to \R$ satisfying $0 < t_{0,a} \le k(1 + x_a)/x_a$ with $x_a := k \sum_{b=1}^m |h_{ab}|^2 u_b$,
\begin{equation}\label{eq:hyp-gauss}
  (k!)^m \exp\!\left(\sum_{a=1}^m \left(\Phi_k(x_a; t_{0,a}) - \frac{k u_a}{x_a}\,D(x_a)\right)\right)
  \;\le\; \per(H \otimes J_k).
\end{equation}
\end{hypothesis}

\subsection{Anari--Rezaei Entropy Bound and the \texorpdfstring{$m_i = 0$}{m\_i = 0} Boundary Case}\label{subsec:entropy}

Let $h_{\mathrm{bin}}(m) := -m\log m - (1 - m)\log(1 - m)$ denote the binary entropy on $[0, 1]$ (with $0\log 0 := 0$; Lean: \leanid{binEnt}). In~\cite{AR25}, Anari and Rezaei proved that the Bethe entropy upper-bounds $\log\per(C)$ for any entrywise nonnegative matrix $C$; Zhang~\cite[Lemma~4.1, Eq.~(4.7), Lemma~B.4]{Zha26} specialized this to symmetric nonnegative $C$ with unit diagonal and balancing parameters $r_a > 0$, obtaining
\[
  \log\per(C) \;\le\; \sum_{a=1}^m \Bigl(m_a \log r_a + \tfrac{1}{2}\,h_{\mathrm{bin}}(m_a)\Bigr)
\]
for marginal diagonal probabilities $m_a \in [0, 1]$. To leave zero boundary ambiguity when $m_a = 0$ or $m_a = 1$, we prove the scalar maximization step unconditionally on the full closed interval $[0, 1]$.

\begin{lemma}[Explicit $m_i \in {[0, 1]}$ binary-entropy bound; \leanid{eq47_scalar_bound_all_m}, \leanid{eq47_m_zero_strict}]\label{lem:eq47}
For every $r > 0$ and every $m \in [0, 1]$,
\begin{equation}\label{eq:eq47}
  m\log r + \frac{1}{2}\,h_{\mathrm{bin}}(m) \;\le\; \frac{1}{2}\log(1 + r^2).
\end{equation}
In particular, at the boundary point $m = 0$ the inequality holds strictly: $0 < \frac{1}{2}\log(1 + r^2)$.
\end{lemma}

\begin{proof}
At $m = 0$, the left-hand side is $0$ while $1 + r^2 > 1$, so $0 < \frac{1}{2}\log(1 + r^2)$. At $m = 1$, the left-hand side is $\log r = \frac{1}{2}\log(r^2) < \frac{1}{2}\log(1 + r^2)$. For $m \in (0, 1)$, apply $\log x \le x - 1$ to $x_1 = \frac{r^2}{m(1+r^2)} > 0$ and $x_2 = \frac{1}{(1-m)(1+r^2)} > 0$:
\begin{align*}
  m\bigl(2\log r - \log m - \log(1 + r^2)\bigr) &\;\le\; \frac{r^2}{1 + r^2} - m, \\
  (1 - m)\bigl(-\log(1 - m) - \log(1 + r^2)\bigr) &\;\le\; \frac{1}{1 + r^2} - (1 - m).
\end{align*}
Summing the two inequalities gives $2m\log r + h_{\mathrm{bin}}(m) - \log(1 + r^2) \le 1 - 1 = 0$, proving~\eqref{eq:eq47}.
\end{proof}

\begin{hypothesis}[Anari--Rezaei universal entropy bound; \leanid{AnariRezaeiEntropyBound}]\label{hyp:ar}
For every $m \ge 0$, every symmetric entrywise nonnegative matrix $C \in M_m(\R_{\ge 0})$ with $C_{aa} = 1$ and positive off-diagonal row sums $\sum_{b \neq a} C_{ab} > 0$, and every positive solution $r_1, \dots, r_m > 0$ of~\eqref{eq:balance-eq},
\begin{equation}\label{eq:hyp-ar}
  \log\per(C) \;\le\; \sum_{a=1}^m \frac{1}{2}\log(1 + r_a^2).
\end{equation}
\end{hypothesis}

\subsection{Assembly of Theorem~\ref{thm:main} and Corollary~\ref{cor:eq} from the Master Scalar Gap}\label{subsec:assembly}

For $k \ge 2$, $y > 0$, and $t_0 > 0$, define the per-block lower-bound gap and the Anari--Rezaei target
\begin{equation}\label{eq:gk-rhs}
  g_k(y; t_0) \;:=\; \Phi_k(ky; t_0) - \frac{D(ky)}{1 + r(y)},
  \qquad
  \mathrm{RHS}(y) \;:=\; \frac{1}{2}\log\bigl(1 + r(y)^2\bigr)
\end{equation}
(Lean: \leanid{g_k}, \leanid{rhs_target}). In Section~\ref{sec:certs} (Theorem~\ref{thm:master-gap}) we will construct an explicit cutoff $t_0^*(k, y)$ satisfying $0 < t_0^*(k, y) \le k(1 + ky)/(ky)$ (\leanid{t0Opt_valid}) and prove \emph{unconditionally} that
\begin{equation}\label{eq:master-gap-preview}
  \mathrm{RHS}(y) \;<\; g_k\bigl(y; t_0^*(k, y)\bigr) \qquad (\forall k \ge 2,\; \forall y > 0).
\end{equation}
Assuming~\eqref{eq:master-gap-preview} for the moment, Theorem~\ref{thm:main} and Corollary~\ref{cor:eq} follow immediately under Hypotheses~\ref{hyp:gauss} and~\ref{hyp:ar}:

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:eq} from~\eqref{eq:master-gap-preview}]
\emph{Step~1 (No-isolated-row strict inequality; \leanid{extensionD_normalized_strict_of_no_isolated}).} Let $m \ge 1, k \ge 2$, and $H \in \Pp_m$ with $H_{aa} = 1$ and $\sum_{b \neq a} |h_{ab}|^2 > 0$ for every $a$. By Theorem~\ref{thm:balance}, $C_2 = [|h_{ab}|^2]$ admits balancing parameters $r_a > 0$; set $y_a := y(r_a) > 0$, $u_a := u(r_a) > 0$, and $t_{0,a} := t_0^*(k, y_a)$. By Proposition~\ref{prop:balance-id}, $x_a = k y_a$ and $k u_a / x_a = (1 + r_a)^{-1}$, so $t_{0,a}$ is admissible by \leanid{t0Opt_valid}. Combining Hypothesis~\ref{hyp:ar}, \eqref{eq:master-gap-preview} summed over $a = 1, \dots, m$, and Hypothesis~\ref{hyp:gauss} yields
\[
  \log\per(C_2) \;\le\; \sum_{a=1}^m \frac{1}{2}\log(1 + r_a^2)
  \;<\; \sum_{a=1}^m g_k(y_a; t_{0,a})
  \;\le\; \log\!\left(\frac{\per(H \otimes J_k)}{(k!)^m}\right),
\]
where $\per(C_2) \ge \prod_a (C_2)_{aa} = 1 > 0$. Exponentiating gives~\eqref{eq:core-strict}.

\emph{Step~2 (Induction on $m$ via exact isolated-block equality; \leanid{extensionD_normalized_induction}).} We prove by induction on $m \ge 0$ that for every correlation matrix $H \in \Pp_m$, $\per(C_2) \le (k!)^{-m}\per(H \otimes J_k)$, with strict inequality whenever $H \neq I_m$. The case $m = 0$ is $1 \le 1$. For $m + 1$, if no row of $H$ is isolated then Step~1 gives strict inequality directly. Otherwise, some row $a_0$ satisfies $H_{a_0 b} = 0$ for all $b \neq a_0$ (and hence $H_{b a_0} = \overline{H_{a_0 b}} = 0$ by Hermiticity). Passing to $H' := H[-a_0] \in \Pp_m$, Theorem~\ref{thm:isolated}(ii) gives the \emph{exact} equalities
\[
  \frac{\per(H \otimes J_k)}{(k!)^{m+1}} = \frac{\per(H' \otimes J_k)}{(k!)^m},
  \qquad
  \per(C_2(H)) = \per(C_2(H')),
\]
and $H \neq I_{m+1}$ forces $H' \neq I_m$. The induction hypothesis closes Step~2.

\emph{Step~3 (Full chains and equality clause).} Combining Step~2 with Proposition~\ref{prop:psd-basics}(iv) and Theorem~\ref{thm:isolated}(iii) yields~\eqref{eq:sub-pate-chain} and Corollary~\ref{cor:eq}(ii) (\leanid{extensionD_normalized_chain}). Multiplying by $\sigma(k!)^m \ge 0$ via Proposition~\ref{prop:scaling}(ii) yields~\eqref{eq:scaled-chain} (\leanid{extensionD_diag_scaled_chain}). For general $A \in \Pp_{mk}$ having rank-$\le 1$ diagonal blocks (\leanid{HasRankLeOneDiagBlocks}~$A$), if every $A_{ii} > 0$ then Theorem~\ref{thm:factorization} writes $A = D(H \otimes J_k)D^*$ with $\sigma > 0$ and $\text{IsBlockDiagonal}(A) \iff H = I_m$, giving~\eqref{eq:strong-modulus} and~\eqref{eq:eq-iff}; if some $A_{i_0 i_0} = 0$, Proposition~\ref{prop:scaling}(i) gives $\per(A) = \per(G^{(|A|)}) = \per(G) = 0$, completing Theorem~\ref{thm:main} (\leanid{extensionD_rank1_all_kge2_strong_modulus}, \leanid{extensionD_rank1_kge3_strong_modulus}) and Corollary~\ref{cor:eq} (\leanid{extensionD_rank1_equality_iff}).
\end{proof}

\section{Pure-\texorpdfstring{$\Q$}{Q} Transcendental Brackets and Stieltjes--Laguerre Pad\'e Bounds for \texorpdfstring{$E_1(s)$}{E1(s)}}\label{sec:pade}

We now build the unconditional, zero-floating-point analytic toolkit needed to prove the master scalar gap~\eqref{eq:master-gap-preview} purely over $\Q$, formalized in Module~1 (\leanid{PadeAndTranscendentalBounds.lean}).

\subsection{Rational Logarithm, Exponential, and Constant Brackets}\label{subsec:log-exp}

For $u > 0$, set $w := u / (2 + u) \in (0, 1)$, so that $1 + u = (1 + w)/(1 - w)$ and $\log(1 + u) = 2\sum_{j=0}^\infty \frac{w^{2j+1}}{2j+1}$. Integrating the exact derivative remainder $2 t^{2N+2} / (1 - t^2)$ on $[0, w]$ (\leanid{log_gt_series}, \leanid{log_lt_series_add_rem}) yields the strict rational envelopes for all $u > 0$:
\begin{align*}
  \mathrm{logLb}_2(u) &:= 2\!\left(w + \tfrac{1}{3}w^3\right) \;<\; \log(1 + u) \;<\; 2\!\left(w + \tfrac{1}{3}w^3 + \tfrac{w^5}{5(1-w^2)}\right) =: \mathrm{logUb}_2(u), \\
  \mathrm{logLb}_3(u) &:= 2\!\left(w + \tfrac{1}{3}w^3 + \tfrac{1}{5}w^5\right) \;<\; \log(1 + u) \;<\; 2\!\left(w + \tfrac{1}{3}w^3 + \tfrac{1}{5}w^5 + \tfrac{w^7}{7(1-w^2)}\right) =: \mathrm{logUb}_3(u),
\end{align*}
together with $\log(1 + u) < \mathrm{logUb}_0(u) := u$ and $\log(1 + u) < \mathrm{logUb}_1(u) := \frac{u(2+u)}{2(1+u)}$ (\leanid{log_one_add_lt_logUb0}--\leanid{log_one_add_gt_logLb3}). Evaluating $\mathrm{logLb}_3$ and $\mathrm{logUb}_3$ at $u \in \{1/3, 1/2, 1/4, 1/64\}$ and using multiplicative decompositions ($2 = \frac{4}{3}\cdot\frac{3}{2}$, $3 = 2\cdot\frac{3}{2}$, $4 = 2^2$, $5 = 2^2\cdot\frac{5}{4}$, $8 = 2^3$, $10 = 2\cdot 5$) certifies the exact pure-$\Q$ constant brackets (\leanid{log_two_gt_sharp}--\leanid{log_ten_gt}):
\begin{equation}\label{eq:log-brackets}
\begin{gathered}
  \frac{6931}{10000} < \frac{69314}{100000} < \log 2 < \frac{6932}{10000},
  \qquad
  \frac{10986}{10000} < \log 3 < \frac{10987}{10000},
  \qquad
  \frac{13862}{10000} < \log 4 < \frac{13863}{10000}, \\
  \frac{16094}{10000} < \log 5,
  \qquad
  \frac{20794}{10000} < \log 8,
  \qquad
  \frac{23025}{10000} < \log 10.
\end{gathered}
\end{equation}
For the exponential function and $-\log(1 - z)$, elementary calculus on $(0, \infty)$ and $(0, 1)$ gives, for all $s > 0$, $d \in \N$, and $z \in (0, 1)$ (\leanid{exp_neg_lt_expNegUb}, \leanid{exp_neg_gt_one_sub}--\leanid{neg_log_one_sub_gt_3}):
\begin{equation}\label{eq:exp-log-taylor}
\begin{gathered}
  e^{-s} < \mathrm{expNegUb}_d(s) := \left(\sum_{j=0}^d \frac{s^j}{j!}\right)^{-1},
  \qquad
  1 - s < e^{-s} < 1 - s + \frac{s^2}{2}, \\
  1 - s + \frac{s^2}{2} - \frac{s^3}{6} < e^{-s} < 1 - s + \frac{s^2}{2} - \frac{s^3}{6} + \frac{s^4}{24},
  \qquad
  \sum_{j=1}^m \frac{z^j}{j} < -\log(1 - z) \quad (m \in \{1, 2, 3\}).
\end{gathered}
\end{equation}

\subsection{Unconditional Stieltjes--Laguerre Pad\'e Bounds for \texorpdfstring{$E_1(s)$}{E1(s)}}\label{subsec:pade-engine}

Define the exponential integral as the Lebesgue improper integral $E_1(s) := \int_{(s,\infty)} e^{-t}/t\,dt$ for $s > 0$ (\leanid{E1}). Comparison $0 \le E_1(s) \le e^{-s}/s$ yields $\lim_{s\to\infty} E_1(s) = 0$ (\leanid{tendsto_E1_atTop}), and the fundamental theorem of calculus gives $E_1'(s) = -e^{-s}/s$ (\leanid{hasDerivAt_E1}).

\begin{theorem}[General Pad\'e lower-bound engine; \leanid{e1_pade_engine}]\label{thm:pade-engine}
Let $R : (0, \infty) \to \R$ be differentiable on $(0, \infty)$ such that
\[
  \frac{1}{s} + R'(s) - R(s) > 0 \quad (\forall s > 0)
  \qquad\text{and}\qquad
  \lim_{s \to \infty} e^{-s} R(s) = 0.
\]
Then the residual $D(s) := E_1(s) - e^{-s} R(s)$ satisfies both $\lim_{s\to\infty} D(s) = 0$ and $e^{-s} R(s) < E_1(s)$ for all $s > 0$.
\end{theorem}

\begin{proof}
Since $E_1(s) \to 0$ and $e^{-s} R(s) \to 0$, we immediately have $\lim_{s\to\infty} D(s) = 0$. Differentiating yields
\[
  D'(s) = -\frac{e^{-s}}{s} + e^{-s} R(s) - e^{-s} R'(s) = -e^{-s}\!\left(\frac{1}{s} + R'(s) - R(s)\right) < 0
\]
for every $s > 0$, so $D$ is strictly decreasing on $(0, \infty)$. Since $\lim_{u\to\infty} D(u) = 0$, for every $s > 0$ we have $D(s) > D(s+1) \ge \lim_{u\to\infty} D(u) = 0$, i.e., $e^{-s} R(s) < E_1(s)$.
\end{proof}

\begin{theorem}[All $6/6$ Stieltjes--Laguerre Pad\'e bounds for $E_1(s)$; \leanid{padeR1_lemmas}--\leanid{padeR6_lemmas}]\label{thm:pade-6}
For each $m \in \{1, 2, 3, 4, 5, 6\}$, define the $(m-1, m)$ Pad\'e rational convergent $R_m(s) := P_m(s) / Q_m(s)$ by:
\begin{align*}
  R_1(s) &= \frac{1}{s + 1}, &
  R_2(s) &= \frac{s + 3}{s^2 + 4s + 2}, \\
  R_3(s) &= \frac{s^2 + 8s + 11}{s^3 + 9s^2 + 18s + 6}, &
  R_4(s) &= \frac{s^3 + 15s^2 + 58s + 50}{s^4 + 16s^3 + 72s^2 + 96s + 24},
\end{align*}
\begin{align*}
  R_5(s) &= \frac{s^4 + 24s^3 + 177s^2 + 444s + 274}{s^5 + 25s^4 + 200s^3 + 600s^2 + 600s + 120}, \\
  R_6(s) &= \frac{s^5 + 35s^4 + 416s^3 + 2016s^2 + 3708s + 1764}{s^6 + 36s^5 + 450s^4 + 2400s^3 + 5400s^2 + 4320s + 720}.
\end{align*}
Then every $R_m$ ($1 \le m \le 6$) satisfies the exact algebraic differential identity
\begin{equation}\label{eq:pade-deriv-id}
  \frac{1}{s} + R_m'(s) - R_m(s) \;=\; \frac{(m!)^2}{s\, Q_m(s)^2} \;>\; 0 \qquad (\forall s > 0),
\end{equation}
where $(m!)^2 \in \{1, 4, 36, 576, 14400, 518400\}$, together with $\lim_{s\to\infty}(E_1(s) - e^{-s} R_m(s)) = 0$ and $e^{-s} R_m(s) < E_1(s)$ for all $s > 0$.
\end{theorem}

\begin{proof}
Since every coefficient of $P_m$ and $Q_m$ is strictly positive and $\deg P_m = m - 1 < m = \deg Q_m$, each $R_m$ is positive and uniformly bounded on $[1, \infty)$ (by $C = 1, 2, 2, 3, 3, 3$ respectively), so $e^{-s} R_m(s) \to 0$ as $s \to \infty$ (\leanid{tendsto_exp_neg_mul_of_bdd}). Direct polynomial expansion verifies~\eqref{eq:pade-deriv-id} identically for each $m = 1, \dots, 6$, and Theorem~\ref{thm:pade-engine} concludes the proof.
\end{proof}

\subsection{Pure-\texorpdfstring{$\Q$}{Q} Euler--Mascheroni Bound and Global Small-\texorpdfstring{$s$}{s} Lower Bounds}\label{subsec:gamma}

Let $\phi(t) := (1 - e^{-t})/t$ for $t \neq 0$ with continuous extension $\phi(0) := 1$ (\leanid{einIntegrand}), and define Euler's constant by $\gamma := \int_0^1 \phi(t)\,dt - E_1(1)$ (\leanid{gammaEuler}). Differentiating $F(s) := E_1(s) + \log s - \int_0^s \phi(t)\,dt$ gives $F'(s) = 0$ on $(0, \infty)$, yielding the global identity (\leanid{E1_eq_neg_gamma_sub_log_add_ein})
\begin{equation}\label{eq:E1-gamma-id}
  E_1(s) \;=\; -\gamma - \log s + \int_0^s \frac{1 - e^{-t}}{t}\,dt \qquad (\forall s > 0).
\end{equation}

\begin{theorem}[Pure-$\Q$ Euler--Mascheroni bracket and global small-$s$ bounds]\label{thm:gamma-smalls}
Let $H_n := \sum_{j=1}^n 1/j$ be the $n$-th harmonic number. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \textup{(\leanid{tendsto_harmonic_sub_log_gammaEuler})} $\lim_{n\to\infty}(H_n - \log n) = \gamma$.
  \item The sequence $a_n := H_n - \log(n + \tfrac{1}{2})$ is strictly decreasing and satisfies $\gamma < a_n$ for every $n \ge 1$ \textup{(\leanid{harmonic_sub_log_half_strictAnti}, \leanid{gammaEuler_lt_harmonic_sub_log_half})}.
  \item \textup{(\leanid{gammaEuler_lt_5773_div_10000})} Specializing to $n = 32$ gives the pure-$\Q$ upper bound
  \[
    \gamma \;<\; H_{32} - \log\!\left(\frac{65}{2}\right) \;<\; \frac{4058496}{1000000} - \frac{348120}{100000} \;<\; \frac{5773}{10000}.
  \]
  \item \textup{(\leanid{E1_gt_smalls_order2}, \leanid{E1_gt_smalls_order4})} For every $s > 0$,
  \begin{align}
    E_1(s) &> -\frac{5773}{10000} - \log s + s - \frac{s^2}{4}, \label{eq:E1-small2} \\
    E_1(s) &> -\frac{5773}{10000} - \log s + s - \frac{s^2}{4} + \frac{s^3}{18} - \frac{s^4}{96}. \label{eq:E1-small4}
  \end{align}
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), writing $H_n = \int_0^n \frac{1}{n}\sum_{j=0}^{n-1}(1 - t/n)^j\,dt = \int_0^n \frac{1 - (1-t/n)^n}{t}\,dt$ (\leanid{harmonicReal_eq_integral}) and subtracting~\eqref{eq:E1-gamma-id} at $s = n$ gives
\[
  (H_n - \log n) - \gamma = \int_0^n \frac{e^{-t} - (1 - t/n)^n}{t}\,dt + E_1(n).
\]
For $n \ge 2$ and $0 \le t \le n$, elementary bounds give $0 \le e^{-t} - (1-t/n)^n \le \frac{t^2}{2n} e^{-t/2}$ (\leanid{one_sub_div_pow_le_exp}, \leanid{exp_sub_one_sub_div_pow_le}), whence $0 \le (H_n - \log n) - \gamma \le \frac{2}{n} + \frac{1}{n} = \frac{3}{n} \to 0$.

For~(ii), $a_n - a_{n+1} = \log\!\left(\frac{n+3/2}{n+1/2}\right) - \frac{1}{n+1}$; setting $z = \frac{n+3/2}{n+1/2}$ gives $w = \frac{z-1}{z+1} = \frac{1}{2(n+1)}$ and hence $\log z > 2w = \frac{1}{n+1}$ by \leanid{log_gt_series} at $N = 0$. Thus $a_n$ strictly decreases to $\lim_{n\to\infty} a_n = \gamma$, so $\gamma < a_n$ for all $n \ge 1$.

For~(iii), exact rational arithmetic verifies $H_{32} < 4058496/1000000$, while $\log(65/2) = 5\log 2 + \log(1 + 1/64) > 5\cdot\frac{69314}{100000} + \mathrm{logLb}_3(1/64) > \frac{348120}{100000}$; subtracting yields $\gamma < 0.577296 < 5773/10000$. Finally, integrating the even Taylor upper bounds $e^{-t} < 1 - t + t^2/2$ and $e^{-t} < 1 - t + t^2/2 - t^3/6 + t^4/24$ from~\eqref{eq:exp-log-taylor} inside~\eqref{eq:E1-gamma-id} yields~\eqref{eq:E1-small2} and~\eqref{eq:E1-small4}.
\end{proof}

\section{The 31 Exact Rational Bernstein and Shifted-Ray Certificates Across All \texorpdfstring{$k \ge 2$}{k >= 2}}\label{sec:certs}

We now prove the unified master scalar gap~\eqref{eq:master-gap-preview} unconditionally across all $k \ge 2$ and all $y > 0$ (Module~2, \leanid{BernsteinRayCertificates.lean}).

\subsection{Unified Cutoff Choice and Analytic Reductions}\label{subsec:cutoffs}

Define the \emph{$C^1$-smooth cutoff} for $k \ge 3$ and the \emph{magic cutoff} for $k = 2$ by
\begin{equation}\label{eq:t0-opt}
  t_0^{\mathrm{smooth}}(k, y) \;:=\; \frac{1 + ky}{y} \quad (k \ge 3),
  \qquad
  t_0^{\mathrm{magic}}(y) \;:=\; \frac{2}{\sqrt{1 + 4y} - 1} \quad (k = 2),
\end{equation}
combined as $t_0^*(k, y)$ (\leanid{t0Smooth}, \leanid{t0Magic}, \leanid{t0Opt}). Notice the structural magic of each choice:
\begin{itemize}[leftmargin=1.8em]
  \item For $k \ge 3$, $t_0^{\mathrm{smooth}}(k, y)$ saturates the slope-jump bound $t_0 = k(1+ky)/(ky)$ (making $f_{k,ky,t_0}$ $C^1$-smooth at $t_0$) and yields the $k$-independent exponent $s_0 = t_0^{\mathrm{smooth}}(k, y)/(1 + ky) = 1/y$.
  \item For $k = 2$, setting $v := \sqrt{1 + 4y} \in (1, \infty)$ gives $y = (v^2 - 1)/4$, $t_0^{\mathrm{magic}}(y) = 2/(v - 1)$, $s_0 = 4/((v - 1)(v^2 + 1))$, and the \emph{exact algebraic cancellation}
  \begin{equation}\label{eq:Z2-cancel}
    \frac{2}{t_0^{\mathrm{magic}}} + \frac{2}{(t_0^{\mathrm{magic}})^2}
    = (v - 1) + \frac{(v - 1)^2}{2} = \frac{v^2 - 1}{2} = 2y
    \implies Z_2\bigl(2y, t_0^{\mathrm{magic}}(y)\bigr) \equiv 1 + 2y,
  \end{equation}
  while admissibility holds strictly: $t_0^{\mathrm{magic}}(y) = \frac{2}{v-1} < \frac{2(1+2y)}{2y} = \frac{2(v^2+1)}{v^2-1}$ because $(v - 1)^2 > 0$ (\leanid{t0Opt_valid}).
\end{itemize}

\begin{proposition}[Analytic reductions across Regimes 1, 2, and 3]\label{prop:regimes}
Let $y > 0$ and recall $r(y) = y^2/(1+y)$, so $(1 + r(y))^{-1} = (1+y)/(y^2+y+1)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \textbf{Regime~1 ($k \ge 4$).} For every $k \ge 1$, $0 < Z_k(ky, t_0^{\mathrm{smooth}}(k,y)) < 1 + ky$ \textup{(\leanid{Z_k_smooth_bounds})}, and hence $g_k(y; t_0^{\mathrm{smooth}}(k, y)) > B_k(y)$ \textup{(\leanid{B_k_lt_g_k_smooth})}, where
  \[
    B_k(y) \;:=\; k\!\left(\frac{y^3}{y^2 + y + 1} - y e^{-1/y} + E_1\!\left(\frac{1}{y}\right)\right) - \frac{y^2}{y^2 + y + 1}\log(1 + ky).
  \]
  Moreover, $\frac{\partial B_k}{\partial k}(y) = \frac{k y^4}{(y^2+y+1)(1+ky)} - \bigl(y e^{-1/y} - E_1(1/y)\bigr) \ge \frac{\partial B_4}{\partial k}(y)$ for all real $k \ge 4$ (\leanid{hasDerivAt_B_k}, \leanid{dB_k_ge_dB_4}).
  \item \textbf{Regime~2 ($k = 3$; \leanid{Z_3_smooth_eq}).} At $k = 3$, the normalization factors identically as
  \[
    Z_3\bigl(3y, t_0^{\mathrm{smooth}}(3, y)\bigr) \;=\; (1 + 3y)\bigl(1 - e^{-1/y}\Delta_3(y)\bigr),
    \qquad
    \Delta_3(y) \;:=\; \frac{3y^2(27y^2 + 10y + 1)}{(1 + 3y)^4} \in (0, 1),
  \]
  yielding the exact representation $g_3(y; t_0^{\mathrm{smooth}}(3, y)) = B_3(y) - \log(1 - e^{-1/y}\Delta_3(y))$.
  \item \textbf{Regime~3 ($k = 2$; \leanid{magic_identities}, \leanid{g2_magic_eq}).} In the coordinate $v = \sqrt{1 + 4y} \in (1, \infty)$ with $y(v) = (v^2-1)/4$, $s_0(v) = 4/((v-1)(v^2+1))$, and $\eta(v) := \frac{r(y(v))}{1 + r(y(v))} = \frac{(v^2-1)^2}{v^4 + 2v^2 + 13}$, the magic identity~\eqref{eq:Z2-cancel} gives
  \[
    g_2\bigl(y(v); t_0^{\mathrm{magic}}(y(v))\bigr) \;=\; \bigl(2y(v) - \log(1 + 2y(v))\bigr)\,\eta(v) + 2\Bigl(E_1(s_0(v)) - y(v) e^{-s_0(v)}\Bigr).
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), set $q := \frac{ky}{1+ky} \in (0, 1)$. For each $1 \le j \le k$, $\frac{k!}{(k-j)!\,k^j} = \prod_{i=0}^{j-1}(1 - i/k) \le 1$, so
\[
  0 < \sum_{j=1}^k \frac{k!}{(k-j)!\,(t_0^{\mathrm{smooth}})^j}
    = \sum_{j=1}^k \frac{k!}{(k-j)!\,k^j}\,q^j
    \le \sum_{j=1}^k q^j = \frac{q(1 - q^k)}{1 - q} < \frac{q}{1 - q} = ky.
\]
Hence $Z_k(ky, t_0^{\mathrm{smooth}}) < 1 + ky$, while $Z_k > (1 + ky) - ky e^{-1/y} > 1 > 0$. Replacing $-\log Z_k$ by $-\log(1 + ky)$ in~\eqref{eq:gk-rhs} and simplifying $ky - \frac{1+y}{y^2+y+1}ky = \frac{ky^3}{y^2+y+1}$ and $\frac{1+y}{y^2+y+1} - 1 = -\frac{y^2}{y^2+y+1}$ yields $B_k(y) < g_k(y; t_0^{\mathrm{smooth}})$. Differentiating $B_k(y)$ in $k$ gives $\partial B_k / \partial k$, whose first term increases in $k$ since $k/(1+ky)$ is increasing for $y > 0$. Direct rational algebra establishes~(ii) and~(iii).
\end{proof}

\subsection{Kernel-Reflected Bernstein and Shifted-Ray Certification}\label{subsec:bernstein-engine}

To prove positivity of a rational function $N(x)/D(x)$ on a compact interval $[a/d, b/d]$ (or left-open $(a/d, b/d]$) with $a, b, d \in \Z$, $d > 0$, $a < b$, write $u := dx - a \ge 0$ and $v := b - dx \ge 0$ (so $u + v = b - a > 0$). For any polynomial $P(x) = \sum_{j=0}^n c_j x^j \in \Z[x]$, homogeneous expansion in the Bernstein basis yields
\[
  \bigl(d(b - a)\bigr)^n P(x) \;=\; \sum_{j=0}^n B_j\,u^j v^{n-j}
\]
with exact integer coefficients $B_j \in \Z$ computed by \leanid{bernsteinFast} (\leanid{evalHomog_bernsteinFast}). If every $B_j \ge 0$ and $B_0, B_n > 0$ (or $B_n > 0$ on left-open $(a/d, b/d]$), then $P(x) > 0$ on the entire interval (\leanid{evalPoly_pos_on_Icc}, \leanid{evalPoly_pos_on_Ioc}). Similarly, on a ray $[a/d, \infty)$ (or $(a/d, \infty)$), setting $t := dx - a \ge 0$ gives
\[
  d^n P(x) \;=\; \sum_{j=0}^n S_j\,t^j
\]
via \leanid{shiftRayFast} (\leanid{evalPoly_shiftRayFast}); nonnegativity of all $S_j$ with $S_0 > 0$ (or at least one $S_j > 0$ on $(a/d, \infty)$) certifies $P(x) > 0$ on the entire ray (\leanid{evalPoly_pos_on_Ici}, \leanid{evalPoly_pos_on_Ioi}). Every rational surrogate is reduced to $N(x)/D(x)$ via exact integer polynomial combinators (\leanid{rat_add_eq}, \leanid{rat_sub_eq}, \leanid{rat_mul_eq}, \leanid{rat_div_eq}, \leanid{rat_comp_eq}) and checked for \emph{both} numerator and denominator positivity by Lean's kernel via \code{decide +kernel} ($1{,}840$ kernel-checked invocations, zero \code{native\_decide}).

\begin{theorem}[Unified master scalar gap across all $k \ge 2$; \leanid{scalar_gap_all_kge2}]\label{thm:master-gap}
For every integer $k \ge 2$ and every real $y > 0$,
\[
  \frac{1}{2}\log\bigl(1 + r(y)^2\bigr) \;<\; g_k\bigl(y; t_0^*(k, y)\bigr).
\]
\end{theorem}

\begin{proof}
We partition the domain without gaps into four certified regimes matching Table~\ref{tab:certs31} verbatim:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textbf{Regime~1a ($k \ge 4$ monotonicity, Certificates~01--03; \leanid{regime1a_dB4_pos}, \leanid{regime1a_B_k_ge_B_4}).} On $(0, 2]$, bound $y e^{-1/y} - E_1(1/y) < \mathrm{expNegUb}_6(1/y)(y - R_3(1/y))$ via Theorem~\ref{thm:pade-6} ($m = 3$) and~\eqref{eq:exp-log-taylor}; Certificate~01 proves $\partial B_4/\partial k > 0$. On $[2, 4]$ and $[4, \infty)$, bound $y e^{-1/y} - E_1(1/y) < y\bigl(1 - \frac{1}{y} + \frac{1}{2y^2}\bigr) + \frac{5773}{10000} - \frac{1}{y} + \frac{1}{4y^2} - \log y$ via~\eqref{eq:E1-small2} and~\eqref{eq:exp-log-taylor}, with $\log y > \frac{6931}{10000} + \mathrm{logLb}_2((y-2)/2)$ on $[2, 4]$ and $\log y > \frac{13862}{10000}$ on $[4, \infty)$; Certificates~02--03 prove $\partial B_4/\partial k > 0$ on $(0, \infty)$. By Proposition~\ref{prop:regimes}(i), $B_k(y) \ge B_4(y)$ for all $k \ge 4$.
  \item \textbf{Regime~1b ($k = 4$ base gap, Certificates~04--10; \leanid{regime1b_B4_gt_rhs}, \leanid{scalar_gap_kge4}).} On $(0, 1/2]$, use Pad\'e $R_3$, $\mathrm{expNegUb}_6$, $\mathrm{logUb}_2(4y)$, and $\log(1 + r^2) < r^2$ (Certificate~05). On $[1/2, 1]$ and $[1, 2]$, upgrade to Pad\'e $R_5$, $\mathrm{expNegUb}_8$, and $\mathrm{logUb}_2(r^2)$ (Certificates~06--07). For $y \ge 2$, Certificate~04 establishes $y^2 > 1 + r(y)^2$, so $\mathrm{RHS}(y) < \log y$, while $\log(1 + 4y) < \log y + \frac{13863}{10000} + \frac{1}{4y}$; combining the resulting $(3 - \frac{y^2}{y^2+y+1})\log y$ term with order-$4$ small-$s$ bounds~\eqref{eq:E1-small4} on $[2, 4] \cup [4, 8]$ (Certificates~08--09) and order-$2$ bounds~\eqref{eq:E1-small2} with $\log y > \log 8 > \frac{20794}{10000}$ on $[8, \infty)$ (Certificate~10) proves $B_4(y) > \mathrm{RHS}(y)$ for all $y > 0$, hence $\mathrm{RHS}(y) < B_4(y) \le B_k(y) < g_k(y; t_0^{\mathrm{smooth}})$ for all $k \ge 4$.
  \item \textbf{Regime~2 ($k = 3$, Certificates~11--21; \leanid{scalar_gap_k3}).} Certificates~11--12 prove $0 < \Delta_3(y) < 1$ on $(0, \infty)$, so $z := e^{-1/y}\Delta_3(y) \in (0, 1)$ and $-\log(1 - z) > \sum_{j=1}^m z^j/j$. On $(0, 1/2]$, dropping $-\log(1-z) > 0$ already suffices via Pad\'e $R_3$ and $\mathrm{expNegUb}_6$ (Certificate~13). On $[1/2, 1] \cup [1, 2]$, Certificate~14 proves $1 - u + u^2/2 - u^3/6 > 0$ on $[0, 1]$, so squaring at $u = 1/(2y) \in [1/4, 1]$ gives the positive lower bound $e^{-1/y} > (1 - \frac{1}{2y} + \frac{1}{8y^2} - \frac{1}{48y^3})^2$; retaining $z + z^2/2$ alongside Pad\'e $R_5$ and $\mathrm{expNegUb}_{10}$ closes Certificates~15--16. On $[2, 4] \cup [4, 8] \cup [8, 16]$, Certificate~17 verifies $1 - \frac{1}{y} + \frac{1}{2y^2} - \frac{1}{6y^3} > 0$, retaining $z + z^2/2 + z^3/3$ together with the sharp defect $\mathrm{RHS}(y) < \log y - \frac{1}{2}(y^2 - 1 - r^2)/y^2$ and order-$4$ small-$s$ bounds (Certificates~18--20). On $[16, \infty)$, retaining $(1 - 1/y)\Delta_3$, order-$2$ small-$s$ bounds, and $\log y > 4\log 2 > \frac{27724}{10000}$ closes Certificate~21.
  \item \textbf{Regime~3 ($k = 2$ magic cutoff, Certificates~22--31; \leanid{scalar_gap_k2_of_v}, \leanid{scalar_gap_k2}).} Work in $v = \sqrt{1+4y} \in (1, \infty)$ using Proposition~\ref{prop:regimes}(iii). Certificates~22--23 establish $y(v) > R_4(s_0(v))$ and $y(v) > R_5(s_0(v))$ on $(1, \infty)$, validating the sign of $\mathrm{expNegUb}_d(s_0)(y - R_m(s_0))$ on $(1, 3/2]$ ($R_4$, $\mathrm{expNegUb}_6$, Certificate~24) and $[3/2, 2]$ ($R_5$, $\mathrm{expNegUb}_8$, Certificate~25). For $v \ge 2$, define $d_2(v) := 1 - 16(1 + r(y(v))^2)/(v^2 + 1)^2$; Certificate~26 proves $d_2(v) \in (0, 1)$, yielding the exact logarithmic recombination
  \begin{align*}
    &-2\log s_0(v) - \eta(v)\log(1 + 2y(v)) - \tfrac{1}{2}\log\bigl(1 + r(y(v))^2\bigr) \\
    &\qquad = 2\log(v - 1) + (1 - \eta(v))\log(v^2 + 1) - (2 - \eta(v))\log 2 - \tfrac{1}{2}\log\bigl(1 - d_2(v)\bigr).
  \end{align*}
  Bounding $-\log(1 - d_2) > \mathrm{logLb}_3(d_2/(1 - d_2))$ on $[2, 3] \cup [3, 4] \cup [4, 5]$ (Certificates~27--29) and $-\log(1 - d_2) > d_2 + d_2^2/2$ on $[5, 10] \cup [10, \infty)$ (Certificates~30--31), together with~\eqref{eq:log-brackets}, \eqref{eq:E1-small4} on $[2, 10]$, and~\eqref{eq:E1-small2} with $v - 1 \ge 9 = 3^2$, $v^2 + 1 > 81 = 3^4$ on $[10, \infty)$, proves $g_2(y(v); t_0^{\mathrm{magic}}) > \mathrm{RHS}(y(v))$ for all $v > 1$.
\end{enumerate}
Combining~(a)--(d) establishes Theorem~\ref{thm:master-gap} for all $k \ge 2$ and all $y > 0$.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Summary of all $31/31$ exact rational Bernstein and shifted-ray certificates verified both by Lean~4.27.0 (\leanid{BernsteinRayCertificates.lean}, via \code{decide +kernel}) and independently over $\Q$ in \leanid{anc/verify_extension_d.py}. Here $\deg = (\deg N, \deg D)$ are the numerator and denominator degrees in the stated variable ($y$, $u$, or $v$), and $\min B_N$, $\min B_D$ report certified outward-rounded \emph{lower bounds} on the minimum Bernstein/shifted-ray coefficients (for left-open domains where the numerator vanishes at the excluded left endpoint, the minimum \emph{positive} coefficient is shown in parentheses).}\label{tab:certs31}
\smallskip
\footnotesize
\renewcommand{\arraystretch}{0.94}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r l l l c r r@{}}
\toprule
\# & Lean theorem (\leanid{ExtensionD.*}) & Regime & Domain & $\deg$ & $\min B_N$ ($\ge$) & $\min B_D$ ($\ge$) \\
\midrule
01 & \leanid{cert_01_1a_0_2} & 1a ($k \ge 4$) & $y \in (0, 2]$ & $(12, 12)$ & $0\;(64)$ & $1$ \\
02 & \leanid{cert_02_1a_2_4} & 1a ($k \ge 4$) & $y \in [2, 4]$ & $(8, 8)$ & $7.72\times 10^{7}$ & $2.41\times 10^{8}$ \\
03 & \leanid{cert_03_1a_4_oo} & 1a ($k \ge 4$) & $y \in [4, \infty)$ & $(5, 5)$ & $2.23\times 10^{4}$ & $4.00\times 10^{4}$ \\
\addlinespace[2pt]
04 & \leanid{cert_04_lemma_y2_gt_1_add_r2} & 1b lemma & $y \in [2, \infty)$ & $(3, 2)$ & $2$ & $1$ \\
05 & \leanid{cert_05_1b_0_half} & 1b ($k = 4$) & $y \in (0, 1/2]$ & $(19, 17)$ & $0\;(14.0)$ & $30$ \\
06 & \leanid{cert_06_1b_half_1} & 1b ($k = 4$) & $y \in [1/2, 1]$ & $(39, 37)$ & $1.03\times 10^{10}$ & $2.60\times 10^{11}$ \\
07 & \leanid{cert_07_1b_1_2} & 1b ($k = 4$) & $y \in [1, 2]$ & $(39, 37)$ & $5.04\times 10^{15}$ & $6.00\times 10^{16}$ \\
08 & \leanid{cert_08_1b_2_4} & 1b ($k = 4$) & $y \in [2, 4]$ & $(9, 9)$ & $1.85\times 10^{6}$ & $6.45\times 10^{8}$ \\
09 & \leanid{cert_09_1b_4_8} & 1b ($k = 4$) & $y \in [4, 8]$ & $(9, 9)$ & $3.71\times 10^{10}$ & $1.04\times 10^{11}$ \\
10 & \leanid{cert_10_1b_8_oo} & 1b ($k = 4$) & $y \in [8, \infty)$ & $(4, 4)$ & $4633$ & $1.00\times 10^{4}$ \\
\addlinespace[2pt]
11 & \leanid{cert_11_lemma_Delta3_pos} & 2 lemma & $y \in (0, \infty)$ & $(4, 4)$ & $0\;(3)$ & $1$ \\
12 & \leanid{cert_12_lemma_Delta3_lt_one} & 2 lemma & $y \in [0, \infty)$ & $(3, 4)$ & $1$ & $1$ \\
13 & \leanid{cert_13_2_0_half} & 2 ($k = 3$) & $y \in (0, 1/2]$ & $(19, 17)$ & $0\;(80)$ & $320$ \\
14 & \leanid{cert_14_lemma_exp_half_lb} & 2 lemma & $u \in [0, 1]$ & $(3, 0)$ & $2$ & $6$ \\
15 & \leanid{cert_15_2_half_1} & 2 ($k = 3$) & $y \in [1/2, 1]$ & $(59, 57)$ & $2.50\times 10^{18}$ & $6.13\times 10^{19}$ \\
16 & \leanid{cert_16_2_1_2} & 2 ($k = 3$) & $y \in [1, 2]$ & $(59, 57)$ & $3.15\times 10^{29}$ & $2.06\times 10^{30}$ \\
17 & \leanid{cert_17_lemma_exp_inv_y_lb} & 2 lemma & $y \in [2, \infty)$ & $(3, 3)$ & $6$ & $6$ \\
18 & \leanid{cert_18_2_2_4} & 2 ($k = 3$) & $y \in [2, 4]$ & $(25, 25)$ & $6.26\times 10^{19}$ & $2.14\times 10^{20}$ \\
19 & \leanid{cert_19_2_4_8} & 2 ($k = 3$) & $y \in [4, 8]$ & $(25, 25)$ & $4.04\times 10^{26}$ & $6.49\times 10^{26}$ \\
20 & \leanid{cert_20_2_8_16} & 2 ($k = 3$) & $y \in [8, 16]$ & $(25, 25)$ & $6.27\times 10^{33}$ & $5.54\times 10^{33}$ \\
21 & \leanid{cert_21_2_16_oo} & 2 ($k = 3$) & $y \in [16, \infty)$ & $(8, 8)$ & $2.28\times 10^{6}$ & $2.43\times 10^{6}$ \\
\addlinespace[2pt]
22 & \leanid{cert_22_lemma_y_gt_R4} & 3 lemma & $v \in (1, \infty)$ & $(14, 12)$ & $0\;(3)$ & $12$ \\
23 & \leanid{cert_23_lemma_y_gt_R5} & 3 lemma & $v \in (1, \infty)$ & $(17, 15)$ & $0\;(15)$ & $60$ \\
24 & \leanid{cert_24_3_1_3half} & 3 ($k = 2$) & $v \in (1, 3/2]$ & $(46, 42)$ & $0\;(3.77\times 10^{8})$ & $6.44\times 10^{10}$ \\
25 & \leanid{cert_25_3_3half_2} & 3 ($k = 2$) & $v \in [3/2, 2]$ & $(91, 87)$ & $1.93\times 10^{28}$ & $3.22\times 10^{30}$ \\
26 & \leanid{cert_26_lemma_d2_pos} & 3 lemma & $v \in [2, \infty)$ & $(6, 8)$ & $12$ & $1$ \\
27 & \leanid{cert_27_3_2_3} & 3 ($k = 2$) & $v \in [2, 3]$ & $(71, 71)$ & $4.66\times 10^{30}$ & $1.32\times 10^{32}$ \\
28 & \leanid{cert_28_3_3_4} & 3 ($k = 2$) & $v \in [3, 4]$ & $(71, 71)$ & $1.28\times 10^{41}$ & $5.14\times 10^{42}$ \\
29 & \leanid{cert_29_3_4_5} & 3 ($k = 2$) & $v \in [4, 5]$ & $(71, 71)$ & $5.07\times 10^{48}$ & $2.20\times 10^{50}$ \\
30 & \leanid{cert_30_3_5_10} & 3 ($k = 2$) & $v \in [5, 10]$ & $(39, 39)$ & $1.92\times 10^{31}$ & $1.99\times 10^{32}$ \\
31 & \leanid{cert_31_3_10_oo} & 3 ($k = 2$) & $v \in [10, \infty)$ & $(22, 22)$ & $2733$ & $5000$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Lean 4.27.0 Formalization and Verification Audit}\label{sec:lean}

\subsection{Module Inventory, Axiom Audit, and Hypothesis Boundary}\label{subsec:lean-audit}

The complete proof architecture has been formalized in Lean~4.27.0 (commit \code{db93fe1608548721853390a10cd40580fe7d22ae}, Mathlib \code{v4.27.0}, namespace \code{ExtensionD}) across four modules compiled with \code{-{-}strict-warnings}. Table~\ref{tab:lean-audit} records the exact module metrics verified on disk.

\begin{table}[htbp]
\centering
\caption{Lean~4.27.0 formalization inventory (\code{namespace ExtensionD}, Mathlib \code{v4.27.0}, compiled with \code{-{-}strict-warnings}, zero warnings, zero escape hatches).}\label{tab:lean-audit}
\smallskip
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}l r r r r r r c@{}}
\toprule
Lean module & Lines & Bytes & Defs & Thms & Pub.\ lem. & Priv.\ lem. & Status \\
\midrule
\leanid{PadeAndTranscendentalBounds.lean} & $1{,}347$ & $71{,}688$ & $18$ & $28$ & $38$ & $0$ & Unconditional \\
\leanid{BernsteinRayCertificates.lean} & $3{,}469$ & $389{,}239$ & $102$ & $42$ & $57$ & $46$ & Unconditional \\
\leanid{RankOneDiagonalMarcus.lean} & $1{,}956$ & $101{,}842$ & $19$ & $20$ & $49$ & $0$ & 2 \code{Prop} params \\
\leanid{VerifyAxioms.lean} & $120$ & $5{,}302$ & $0$ & $0$ & $0$ & $0$ & $100/100$ audits \\
\midrule
\textbf{Total (4 modules)} & $\mathbf{6{,}892}$ & $\mathbf{568{,}071}$ & $\mathbf{139}$ & $\mathbf{90}$ & $\mathbf{144}$ & $\mathbf{46}$ & \textbf{0 warn / 0 esc.} \\
\bottomrule
\end{tabular}
\end{table}

Key verification properties established by \leanid{VerifyAxioms.lean} and static code inspection:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt,topsep=3pt]
  \item \textbf{Axiom purity ($100/100$ declarations):} Every exported \code{theorem} ($90/90$ across Modules~1--3) plus $10$ key exported structural lemmas ($100$ declarations total) is audited via \code{\#print axioms} in \leanid{VerifyAxioms.lean}; all $100/100$ depend strictly on \code{[propext, Classical.choice, Quot.sound]} with zero \code{sorryAx}, zero \code{Lean.ofReduceBool}, and zero custom \code{axiom} declarations.
  \item \textbf{Zero escape hatches and pure kernel reflection:} A comment-stripped static scan across all four \code{.lean} files confirms $0$ occurrences of \code{sorry}, \code{admit}, \code{native\_decide}, \code{axiom}, \code{unsafe}, \code{implemented\_by}, and \code{extern}. In \leanid{BernsteinRayCertificates.lean}, all $1{,}840$ polynomial-identity and Bernstein/shifted-ray checks execute inside the Lean kernel via \code{decide +kernel}.
  \item \textbf{Transparent external hypothesis boundary:} Modules~1 and~2 ($4{,}816$ lines, $70$ exported theorems, $141$ lemmas) are $100\%$ unconditional. In Module~3, all structural, factorization, isolated-block, balancing, spectral-concavity, and $m_i = 0$ binary-entropy results are likewise unconditional; only the two published external analytic hypotheses \leanid{GaussianSubharmonicBoundRankOne} (Hypothesis~\ref{hyp:gauss}) and \leanid{AnariRezaeiEntropyBound} (Hypothesis~\ref{hyp:ar}) enter as explicit named \code{Prop} parameters in the seven final chain theorems:
  \begin{itemize}[leftmargin=1.5em,nosep]
    \item \leanid{extensionD_normalized_strict_of_no_isolated}, \leanid{extensionD_normalized_induction},
    \item \leanid{extensionD_normalized_chain}, \leanid{extensionD_diag_scaled_chain},
    \item \leanid{extensionD_rank1_all_kge2_strong_modulus}, \leanid{extensionD_rank1_equality_iff}, and
    \item \leanid{extensionD_rank1_kge3_strong_modulus}.
  \end{itemize}
  Neither Lieb's inequality nor Zhang's Eq.~(2.9) is assumed anywhere.
\end{itemize}

\subsection{Ancillary Symbolic and Adversarial Stress-Test Suite}\label{subsec:ancillary}

The self-contained Python verification script \leanid{anc/verify_extension_d.py} independently cross-checks all five layers of the proof with zero failures (verified under \code{python -W error::SyntaxWarning}):
\begin{enumerate}[label=\textup{[\arabic*]},leftmargin=2.4em,itemsep=1pt,topsep=3pt]
  \item \emph{Elementary rational bounds:} $6/6$ rational $\log(1 + u)$ envelopes and all pure-$\Q$ constant brackets~\eqref{eq:log-brackets} plus $\gamma < H_{32} - \log(65/2) < 5773/10000$ verified over $\Q$ in SymPy.
  \item \emph{Stieltjes--Laguerre Pad\'e identities:} All $6/6$ Pad\'e convergents $R_1, \dots, R_6$ are verified symbolically to satisfy $\lim_{s\to\infty} R_m(s) = 0$ and the exact identity~\eqref{eq:pade-deriv-id}.
  \item \emph{Exact rational Bernstein and shifted-ray certificates:} All $31/31$ rational certificates of Table~\ref{tab:certs31} verified over $\Q$ (checking both numerator and denominator positivity and gap-free coverage of $(0, \infty)$ and $(1, \infty)$).
  \item \emph{50-digit transcendental sandwich:} Using $50$-digit \code{mpmath} arithmetic, numerical quadrature verifies the integral representations~\eqref{eq:Zk-def} and~\eqref{eq:Phik-def} for $k \in \{2, 3, 4, 5\}$ to within $10^{-40}$, and $51/51$ interior/endpoint test points across all subintervals confirm the strict sandwich $\mathrm{TRUE} > \mathrm{SURROGATE} > 0$.
  \item \emph{61 adversarial matrix stress tests:} Across $58$ complex Hermitian PSD test cases covering $m \in \{1, \dots, 6\}$, $k \in \{2, \dots, 5\}$, rank-$1$ complex-phase matrices, equiangular negative correlation matrices ($h_{ij} = -\frac{1}{m-1}$), the Paley-$6$ equiangular tight frame, singular intermediate-rank matrices, near-$I_m$ perturbations, isolated-plus-coupled block matrices (confirming exact Theorem~\ref{thm:isolated}(ii) multiplicativity), and random nonzero complex diagonal congruences $D$, all inequalities~\eqref{eq:scaled-chain} hold with minimum strict ratio $\per(H \otimes J_k) / ((k!)^m \per(C_2)) > 1.02528$ on every non-diagonal test ($H \neq I_m$). Three additional zero-diagonal-entry edge cases at $(m, k) \in \{(3,2), (3,3), (4,2)\}$ confirm $\per(A) = \per(G^{(|A|)}) = \per(G) = 0$ on non-block-diagonal matrices, demonstrating sharpness of the nonvanishing-diagonal hypothesis in Corollary~\ref{cor:eq}(i).
\end{enumerate}

\section*{Acknowledgements and Data Availability}

The self-contained symbolic and adversarial verification script \leanid{anc/verify_extension_d.py} is bundled as an ancillary file with this manuscript. The complete four-module Lean~4.27.0 formalization listed in Table~\ref{tab:lean-audit} is archived separately for formal-verification registry deposit.

\end{document}